\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array,tabularx,longtable,enumitem,float}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{graphicx}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}

\newcommand{\mathscr}[1]{\mathfrak{#1}}
\newcommand{\Zp}{\mathbb Z_p}

\newcommand{\CT}{\operatorname{CT}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\cL}{\mathcal L}
\newcommand{\DD}{\mathcal D}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}

\newcommand{\markbox}[1]{\par\smallskip\noindent#1\par\smallskip}
\hypersetup{pdftitle={Inhomogeneous Picard–Fuchs equations and the arithmetic of the banana integral},pdfauthor={Santiago Pineda Montoya and Vedran Menđušić}}
\title[Inhomogeneous Picard--Fuchs equations]{Inhomogeneous Picard--Fuchs equations and the arithmetic of the banana integral}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Santiago Pineda Montoya, Independent Researcher, Colombia}
\email{sapinedamoscience@gmail.com}
\urladdr{\href{https://orcid.org/0000-0001-5736-6634}{ORCID 0000-0001-5736-6634}}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\address{Vedran Men{\dj}u\v{s}i\'c, Independent Researcher, Croatia}
\date{}
\makeatletter
\def\@@and{and}

\let\OriginalAuthors\@setauthors
\def\@setauthors{\OriginalAuthors\par\nobreak\smallskip
  \centerline{\normalfont\small\itshape Research Manuscript}}
\makeatother
\begin{document}
\begin{abstract}
Integration over a chain with boundary selects a particular solution of a Picard--Fuchs equation. For the three-loop banana we study two operations. Dividing by the period gives the Eichler integral of an Eisenstein series. Taking the Hadamard product with the generating function of the central binomial coefficients gives a Calabi--Yau equation whose physical solution fixes a period of a cusp form. We prove that truncations of the homogeneous solution at the same point recover the unit root of this form at every ordinary prime. Twelve explicit modular symbols give the even measure and its interpolation factors. A congruence between symbols yields a sharp divisibility result by $120$ for even twists and determines the Iwasawa invariants of both even branches at $p=5$ for this choice of period.
\end{abstract}
\maketitle
\section{Arithmetic result}
Let $q=e^{2\pi i\tau}$, $\eta_d=\eta(d\tau)$ and
\[
 f(q)=(\eta_1\eta_2\eta_3\eta_6)^2=\sum_{n\ge1}a_nq^n,\quad
 D_n=\sum_{k=0}^n\binom nk^2\binom{2k}k\binom{2n-2k}{n-k}.
\]
For a prime $p\ge5$, $m\ge1$ and $s\ge0$, write
\[
 H_s(m)=\sum_{0\le n<mp^s}\binom{2n}n\frac{D_n}{64^n},\qquad
 H_{-1}(m)=0,\qquad H_s=H_s(1).
\]
\begin{thm}\label{main}
For all such $p,m$ and $s\ge1$ we have
\begin{equation}
 H_s(m)-a_pH_{s-1}(m)+p^3H_{s-2}(m)\in p^s\Zp. \label{asd}
\end{equation}
If $p\nmid a_p$ and $H_0(m)$ is a unit, the quotient $H_s(m)/H_{s-1}(m)$ determines modulo $p^s$ the unit root $\alpha_p$ of $X^2-a_pX+p^3$. If $p\mid a_p$, then $H_s(m)\in p^s\Zp$.
\end{thm}
\markbox{The theorem applies at the point $z=1/64$ of the AESZ 16 operator. There the inhomogeneous solution takes the value $12L(f,3)$ by a Bessel moment evaluation of Zhou. A separate proof in \cite{PG19} gives precision $p^{4s-1}$ for the truncations in this theorem.}

\section{What the source determines}
Let $K$ be a differential field of characteristic zero with derivation $\partial_z$, or the ring of functions on an affine open subset of a smooth curve with étale coordinate $z$ on which the coefficients are regular. Fix the connection $\nabla=d-A\,dz$ on $M=K^r$. A column $b$ gives the system
\[
 dY=AY\,dz+b\,dz,\qquad
 d\binom{Y}{1}=\begin{pmatrix}A&b\\0&0\end{pmatrix}\binom{Y}{1}dz .
\]
This gives an extension $0\to M\to E_b\to\mathbf1\to0$. In this differential formulation the quotient is trivial. For a vector-valued source replace $\mathbf1$ by its own module.

\begin{thm}\label{ext}
With the end terms identified, the extension class is $[b\,dz]$ in $M\,dz/\nabla M$. For a monic scalar operator $\cL$ in companion form, two sources $u,v$ give the same class if and only if $u-v\in\cL(K)$.

In dimension one, over a $p$-adic coefficient ring stable under a Frobenius lift $\sigma$, let $P:\sigma^*M\to M$ be a horizontal isomorphism and $\kappa$ an invertible constant scalar. There is a horizontal isomorphism of the extensions inducing $P,\kappa$ if and only if
\begin{equation}
 [P\sigma^*(b\,dz)]=\kappa[b\,dz].\label{frob}
\end{equation}
When such additional columns exist, they form an affine space under the horizontal sections of $M$.
\end{thm}
\begin{proof}
Under $Y'=Y-h$ the new form is $b\,dz-\nabla h$. Every change fixing the end terms has this form. In companion form the first $r-1$ equations for the difference force $h=(h_0,\partial_z h_0,\ldots,\partial_z^{r-1}h_0)^t$ and the last requires $\cL h_0=u-v$. For Frobenius, horizontality of the upper right block of $\left(\begin{smallmatrix}P&c\\0&\kappa\end{smallmatrix}\right)$ reads
\[
 \nabla c=\kappa b\,dz-P\sigma^*(b\,dz).
\]
This proves both implications and describes the ambiguity. The pullback includes $d\sigma(z)$.
\end{proof}
For a lattice and an integral morphism we require membership in the integral image of $\nabla$. If the diagonal blocks are no longer units, one requires a morphism without imposing an integral inverse. Under $Y'=Y-h$ the column changes to $c+P\sigma^*h-\kappa h$.

\textbf{Example.} On the torus, $dY=dz/z$ has nonzero class by its residue. For $\sigma(z)=z^p$, $P=1$ and $\kappa=p$ the equation admits any constant $c$. Even with Frobenius there remains a choice of branch or initial value.

\section{From the domain of integration to arithmetic}
In a geometric pair $(X_z,B_z)$, a relative form and a chain with boundary in $B_z$ give a period. Suppose that after transport of the chain a Picard--Fuchs relation gives $\cL\omega_z=d_x\eta_z$ in the interior and that differentiation and Stokes's theorem apply. For fixed endpoints,
\[
 \cL\int_{\Gamma_z}\omega_z=\int_{\partial\Gamma_z}\eta_z.
\]
If the boundary moves, transport terms also contribute. When the boundary contribution belongs to another finite-dimensional system $N$, the connection is block triangular. The relevant complex for the extension is that of $\operatorname{Hom}(N,M)$, with differential $dh-A_Mh\,dz+hA_N\,dz$. This follows by multiplying the blocks of \S{}2. A rational scalar source is the case of a trivial quotient.

\textbf{Data to transport.} One retains the extension class, the form, the chain or boundary condition, and the coordinate identifications. Comparison of $p$-adic realizations requires specifying the lattice, Frobenius and the functional to be evaluated. Given these data one can ask whether two representations produce the same measure. An abstract differential extension may have no known geometric realization.

\textbf{Extraction at a cusp.} Suppose $t=q+O(q^2)$, $\Theta(0)=1$, $w(0)=0$, $\delta=q\,d/dq$ and $\delta^a(w(t)/\Theta)=g=\sum_{j\ge1}g_jq^j$, with $a\ge1$. Put
\[
 K(N,k)=[q^k](q/t)^N\Theta\,\delta t/t.
\]
The residue of $w(t)t^{-N}dt/t$ gives exactly
\[
 [t^N]w=\sum_{j=1}^N K(N,N-j)\frac{g_j}{j^a},\qquad
 [t^N]\Theta(q(t))=K(N,N).
\]
The homogeneous function uses the diagonal. The particular solution depends on the entire row. To obtain measures from these sums one must specify which index is retained and prove boundedness and compatibility.

\markbox{\textbf{Choice of index.} For the Apéry companion at $p=5$ and height one, the harmonic measure of \cite[\S{}2]{PG12} and the measure assigning to the point $j/5^{v_5(j)}$ the mass $125K(5,5-j)g_j/j^3$ have equal total mass. For the latter use row $\gamma$ of \cite{PG11} and $a=3$ in the preceding extraction. This gives
\[
 \begin{aligned}
 (K(5,k))_{k=0}^4&=(1,53,1351,21265,210180),\\
 (g_j)_{j=1}^5&=(1,-19,91,-179,126).
 \end{aligned}
\]
The moments of $x^4$ are respectively $2067711259/9$ and $-33376749$, with residues $1$ and $126$ modulo $625$.}

In \S{}9 we choose a canonical index for the modular realization, namely the cusp $a/p^r$ of a symbol. Identifying this realization with Frobenius on the entire relative period would require an additional comparison theorem.

\section{One integral and two forms of weight four}
In two dimensions with four unit masses, put
\[
 R(x)=(1+x_1+x_2+x_3)(1+x_1^{-1}+x_2^{-1}+x_3^{-1}),\quad
 I(T)=\int_{\mathbb R_{>0}^3}\frac{\prod_j dx_j/x_j}{R(x)-T}.
\]
For $T\notin[16,\infty)$ the integral converges locally uniformly since $R(e^y)\ge\exp(\max_j|y_j|)$ and $R\ge16$. By the multinomial theorem, grouping the four indices in two pairs, $D_n=\CT_x R^n$. Let $G(z)=\sum D_nz^n$. With $\theta=z\,d/dz$ and
\[
 \DD=\theta^3-2z(2\theta+1)(5\theta^2+5\theta+2)+64z^2(\theta+1)^3,
\]
we have $\DD G=0$. Let $W$ be the unique series with $W(0)=0$ and $\DD W=z$. By Bloch, Kerr and Vanhove \cite{bkv}, changing $T=64z$ gives
\begin{equation}
 I(64z)=7\zeta(3)G(z)-24W(z). \label{banana}
\end{equation}
The positive domain selects the multiple of $G$. The source class alone leaves this multiple free.

Write $\Delta(t)=(1+4t)(1+16t)$ and
\[
 t=\left(\frac{\eta_2\eta_6}{\eta_1\eta_3}\right)^6,\quad
 \Theta=G(-t)=\frac{\eta_1^4\eta_3^4}{\eta_2^2\eta_6^2},\quad
 g=\frac{E_4(q)-E_4(q^2)-9E_4(q^3)+9E_4(q^6)}{240}.
\]
Here $E_4=1+240\sum_{n\ge1}\sigma_3(n)q^n$. The Domb parametrization and Shvets's Eichler integral \cite[\S{}3]{shv} give
\[
 \delta^3\left(\frac{I(-64t)/\Theta-I(0)}{24}\right)=g,\qquad
 g=\frac{(\delta t/t)^3 t}{\Theta\Delta(t)}.
\]
Identity $(\delta t/t)^2=\Theta^2\Delta(t)$ can be checked in weight four and level six. The logarithmic derivative is modular since $t$ is a modular function. At the simple poles of $t$ at the cusps, $\Theta$ has simple zeros. Both expressions are holomorphic and their terms of degrees $0$ through $4$ agree, reaching the Sturm bound. Choose the root with constant term one. Thus
\begin{equation}
 \boxed{\quad f=t\Theta^2,\qquad g=\Theta\,\delta t=f\sqrt{\Delta(t)}.\quad}\label{fg}
\end{equation}
The first equality follows by cancelling eta factors. The other relates the germs of an Eisenstein series and a cusp form. The multiplier depends on the parameter. In particular, the identity does not equate their Dirichlet series. In \cite{PG18}, the series $g$ yields Kubota--Leopoldt values. Here we follow the other construction.

\section{The complex value fixing the normalization}
Let $\mathcal B$ be the Hadamard product with $(1-4z)^{-1/2}$, that is, multiplication of coefficient $n$ by $C_n=\binom{2n}{n}$. Write $U=\mathcal BG$, $J=\mathcal B(I(64\,\cdot))$. With
\[
 \cL_4=\theta^4-4z(2\theta+1)^2(5\theta^2+5\theta+2)
       +256z^2(2\theta+1)(\theta+1)^2(2\theta+3)
\]
we obtain $[z^n]\cL_4\mathcal BY=nC_n[z^n]\DD Y$ using $nC_n=2(2n-1)C_{n-1}$. In particular
\begin{equation}
 \cL_4 U=0,\qquad \cL_4J=-48z,\qquad
 J=7\zeta(3)U-24\mathcal BW. \label{h}
\end{equation}
The operator is the product $I*\alpha$ of the AESZ catalogue. The coefficient of $\theta^4$ is $(1-16z)(1-64z)$. The first real singular point of the equation, $z_*=1/64$, enters in two ways.

By the beta integral for $C_n/4^n$ and the Bessel representation of \cite{bkv},
\[
 J(z)=\frac1\pi\int_0^1\frac{I(256zu)}{\sqrt{u(1-u)}}\,du
 =8\int_0^\infty x I_0(8\sqrt z\,x)^2K_0(x)^4\,dx .
\]
At $0\le z<1/16$ the second identity follows by averaging $I_0(2v\sqrt u)$ coefficientwise to obtain $I_0(v)^2$. The first integral, which continues the germ to $\mathbb C\setminus[1/16,\infty)$ \cite{PG15}, is regular near $z_*$ since $256z_*u\le4<16$. Zhou's Bessel moment evaluation \cite[Theorem 4.2.3]{zhou} gives
\begin{equation}
 J(z_*)=12L(f,3). \label{zhou}
\end{equation}
The sum $H_s$ truncates $U$ at $z_*$. The conclusion of Theorem \ref{main} uses only these rational coefficients. It requires no $p$-adic substitution in the Bessel integral.

To fix the period for modular symbols, let $A=\int_0^\infty f(iy)\,dy>0$, writing $f(\tau)$ when the argument lies in the upper half-plane. The transformation of $\eta$ gives $f(i/(6y))=36y^4 f(iy)$. A change of variable and the Mellin transform give
\[
 \frac A6=\int_0^\infty y^2 f(iy)\,dy=\frac{2L(f,3)}{(2\pi)^3},
 \qquad \boxed{A=\frac{J(z_*)}{(2\pi)^3}}.
\]
We use the imaginary part of the integrals from $0$ to $i\infty$ divided by $A$. This choice accounts for the sign and the factor $1/6$ in the quadratic moment.

\section{The differential giving the Hecke coefficients}
For $h\ge0$ put $B_h=\CT_x(16-R)^h$. The binomial transform gives
\[
 \sum_{h\ge0} B_hY^h=\frac1{1-16Y}\,G\left(\frac{-Y}{1-16Y}\right).
\]
Let $X=X(u)=\sqrt{t(u^2)/(1+16t(u^2))}=u+O(u^3)$. Both $X$ and its compositional inverse have coefficients in $\Z[1/2]$ by expansion of the eta products.
\begin{lem}\label{diff}
As formal differentials we have
\begin{equation}
 \sum_{h\ge0}B_hX^{2h}\,dX=(f(u)+2f(u^2))\frac{du}{u}.\label{eqdiff}
\end{equation}
\end{lem}
\begin{proof}
In this proof $t,\Theta$ without an argument are evaluated at $u^2$. On substituting $Y=X^2$ the factor on the left is $(1+16t)\Theta$. By \S{}4, $u\,dX/du=X\Theta\sqrt{\Delta(t)}/(1+16t)$. The product equals $\sqrt t\,\Theta^2\sqrt{1+4t}$. Its square is $f(u^2)^2(t^{-1}+4)$. It suffices to check that, with $\eta_d$ now in the variable $u$,
\[
 f(u)^2+4f(u)f(u^2)=\frac{f(u^2)^2}{t}
 =\frac{\eta_2^{10}\eta_6^{10}}{\eta_4^2\eta_{12}^2}.
\]
Both sides are forms of weight eight, level twelve and trivial character. For the eta product, the two sums in the modularity test are multiples of 24 and the product of the indices raised to their respective exponents is a rational square. The orders at the cusps with denominators $1,2,3,4,6,12$ are $3,3,3,2,3,2$. The Sturm bound is $8\cdot24/12=16$. Finite multiplication gives the same initial expansion on both sides:
\[
 u^2-10u^4+37u^6-60u^8+70u^{10}-242u^{12}+512u^{14}-104u^{16}+O(u^{17}).
\]
The coefficient of $u$ in the square root determines the sign.
\end{proof}

The space $S_4(\Gamma_0(6))$ has dimension one and $f$ is its normalized eigenform \cite{lm}. Indeed, the modular curve has genus zero, four cusps and no elliptic points. Cusp forms of weight four correspond to quadratic differentials with at most simple poles at these cusps, a space of dimension one. The eta products give first coefficient $1$ and order one at every cusp. For $p\ge5$, the form $f(u)+2f(u^2)$ has the same eigenvalue $a_p$ for $T_p$.

\section{From the differential to the truncations}
Write $h_s=(p^s-1)/2$, $b_s=B_{h_s}$ and set all terms of negative index in the height sequences equal to zero. The next step is a version of Beukers's change of coordinate \cite[prop.~3]{beu}.

\begin{lem}\label{beuk}
For $s\ge1$ we have $b_s-a_pb_{s-1}+p^3 b_{s-2}\in p^s\Zp$.
\end{lem}
\begin{proof}
Let $L(X)=\sum_{h\ge0} B_h X^{2h+1}/(2h+1)$. By \eqref{eqdiff}, we have $L(X(u))=\sum c_n u^n/n$ with $c_n=a_n+2a_{n/2}$, taking a nonintegral index to give zero. By the Hecke relation, $c_{pn}=a_pc_n-p^3 c_{n/p}$. Hence
\[
 L(X(u))-\frac{a_p}{p}L(X(u^p))+p L(X(u^{p^2}))\in\Zp[[u]] .
\]
In degrees divisible by $p$ the coefficient vanishes. If $V,W\in u\Zp[[u]]$ agree modulo $p$, then $L(V)-L(W)\in p\Zp[[u]]$. Indeed, in the expansion of $(V^n-W^n)/n$ each term with $j\ge1$ factors $V-W$ contains the factor $p^j/j$ times a $p$-adic integer. Thus we may replace $X(u^{p^i})$ by $X(u)^{p^i}$ while preserving integrality and then compose with the inverse of $X(u)$. Extracting $X^{p^s}$ proves the assertion.
\end{proof}

\textbf{A transfer principle.} The coefficient $B_{h_s}$ differs from the sum $H_s$. To pass between them we adapt the decomposition of Mellit and Vlasenko \cite{mv}. Let $\Phi(x,y)$ be a Laurent polynomial in $d$ variables $x$ and an ordinary polynomial in $y$, with coefficients in $\Zp$. Suppose each coordinate of the exponent vector in $x$ has absolute value at most $p-1$ and $\deg_y\Phi\le p-1$. Put
\[
 F_s(y)=\CT_x\prod_{j=0}^{s-1}\Phi(x,y)^{p^j},\qquad F_0=1.
\]
\begin{thm}\label{transfer}
If $F_s$ converges coefficientwise to $\epsilon F$ with $\epsilon\in\Zp^\times$, define $d_s=F_s(1)$ and $T_s(m)=\sum_{0\le n<mp^s}[y^n]F$. For each $m\ge1$ there exists a sequence $e_s(m)\in p^s\Zp$ such that
\begin{equation}
 T_s(m)=\sum_{j=0}^s e_j(m)d_{s-j},\qquad e_0(m)=T_0(m).\label{convo}
\end{equation}
Every linear congruence with constant $p$-adic integer coefficients in the shifts of $d_s$ (negative indices taken to be zero), valid modulo $p^s$ for all $s\ge1$, transfers to $T_s(m)$. If $T_0(m)$ is a unit the converse also holds.
\end{thm}

\section{Proofs of the transfer principle and the main theorem}
\begin{proof}[Proof of Theorem \ref{transfer}]
Write $v=(x,y)$, $R_0=\Phi$ and
\[
 R_i(v)=\Phi(v)^{p^i}-\Phi(v^p)^{p^{i-1}}\quad(i>0).
\]
We have $R_i\in p^i\Zp[x^{\pm1},y]$ by reduction modulo $p$ and successive powering. In the factor $j$ use the telescoping sum of $R_{i_j}(v^{p^{j-i_j}})$ for $0\le i_j\le j$. In each product cut at the least $k\ge1$ such that $j-i_j\ge k$ for every $j\ge k$, allowing $k=s$.

In the first $k$ factors the exponents in each $x$ have absolute value $\le p^k-1$, while the remaining exponents are multiples of $p^k$. Hence the constant terms multiply. Each interior cut $l=1,\ldots,k-1$ is crossed by some interval $j-i_j<l\le j$ with $j<k$. Thus $\sum_{j<k}i_j\ge k-1$. The remaining choices are independent after subtracting $k$ from their positions. Summing over these initial indecomposable blocks gives polynomials $V_k$ such that
\[
 F_s(y)=\sum_{k=1}^s V_k(y)F_{s-k}(y^{p^k}),\quad
 \deg V_k<p^k,\quad V_k\in p^{k-1}\Zp[y].
\]
The valuation justifies passage to the coefficientwise limit. Cancelling $\epsilon$ gives $F(y)=\sum_{k\ge1}V_k(y)F(y^{p^k})$. At cutoff $mp^s$ the terms $k\le s$ contribute exactly $V_k(1)T_{s-k}(m)$ since the degree blocks are complete. The tail $k>s$ contributes
\[
 e_s(m)=\sum_{k>s}\ \sum_{0\le n<mp^s}[y^n]\big(V_k(y)F(y^{p^k})\big)\in p^s\Zp,
\]
by divisibility of $V_k$ and integrality of $F$, which follows from convergence and the fact that $\epsilon$ is a unit. For $s=0$ the entire sum is the tail.

In the formal height variable $Z$, evaluation of the finite polynomials at $y=1$ gives $\sum d_s Z^s=(1-\sum_{k\ge1}V_k(1)Z^k)^{-1}$. The same equation with the tail gives \eqref{convo}. Series whose coefficient of degree $j$ belongs to $p^j\Zp$ form a ring and are invertible in that ring if their constant term is a unit. If $P$ is the polynomial in the shift operator, the hypothesis says precisely that $P(Z)\sum d_s Z^s$ belongs to that ring. Multiplication by $\sum e_s(m)Z^s$, or by its inverse when it exists, proves the two assertions.
\end{proof}

\begin{proof}[Proof of Theorem \ref{main}]
Take $\Phi=(16-yR)^{(p-1)/2}$. Each coordinate of an exponent in $R$ has absolute value at most one. Consequently $\Phi$ satisfies both degree bounds of Theorem \ref{transfer}. Then $F_s=\CT_x(16-yR)^{h_s}$ and $F_s(1)=b_s$. Since $h_s\to-1/2$ and $16^{h_s}=4^{p^s-1}\to\omega(4)/4$ with $\omega$ a Teichmüller representative, the limit up to that unit is
\[
 \CT_x(1-yR/16)^{-1/2}=\sum_{n\ge0} C_n D_n(y/64)^n.
\]
Apply Lemma \ref{beuk} and Theorem \ref{transfer}. If $p\mid a_p$, induction gives the valuation. In the ordinary case put $\beta=p^3/\alpha_p$ to obtain $E_s=\beta E_{s-1}+O(p^s)$ for $E_s=H_s(m)-\alpha_pH_{s-1}(m)$. Thus $E_s\in p^s\Zp$ and the hypothesis on $H_0(m)$ permits division.
\end{proof}

\section{A measure from the normalization of the banana integral}
For $\gamma=\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)\in\mathrm{SL}_2(\Z)$ define, for $j=0,1,2$,
\[
 M_{c,d}(w^j)=A^{-1}\im\int_0^{i\infty} w^j(f|_4\gamma)(w)\,dw.
\]
The index is the row $(c,d)$ modulo six, up to sign. Two representatives with this row differ by left multiplication by an element of $\Gamma_0(6)$, allowing for the sign. Extend $M$ by rational linearity. The following table gives $6M$ on the twelve classes of $\mathbb P^1(\Z/6\Z)$.

\begin{center}
\begin{tabular}{crrr@{\hspace{10mm}}crrr}
\toprule
$(c,d)$&$1$&$w$&$w^2$&$(c,d)$&$1$&$w$&$w^2$\\\midrule
$(0,1)$&6&0&$-1$&$(1,5)$&6&0&$-6$\\
$(1,0)$&1&0&$-6$&$(2,1)$&$-4$&5&2\\
$(1,1)$&6&0&$-6$&$(2,3)$&2&0&$-3$\\
$(1,2)$&$-2$&$-5$&4&$(2,5)$&$-4$&$-5$&2\\
$(1,3)$&$-3$&0&9&$(3,1)$&$-9$&0&3\\
$(1,4)$&$-2$&5&4&$(3,2)$&3&0&$-2$\\
\bottomrule
\end{tabular}
\end{center}
\textbf{Verification of the table.} For a polynomial $P$ of degree at most two, the normalized value on the oriented edge from $b/d$ to $a/c$ is
\begin{equation}
 M_{c,d}\left((cw+d)^2P\left(\frac{aw+b}{cw+d}\right)\right).\label{edge}
\end{equation}
This follows by a change of variable. Denote by $[x,y](P)$ the same functional summed along an edge path between rational cusps. Continued fractions provide such a path and the integral gives path independence. Reversing an edge reverses the sign. The sum around a triangle vanishes.

We specify the elimination over the rationals. For a row $v$, $h=\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)$ and $P=w^j$ write $D(v,h)=M_{vh}((aw+b)^j(cw+d)^{2-j})$. With $S:w\mapsto-1/w$ and $R:w\mapsto-1/(w-1)$ impose in each row
\[
 \sum_{h\in\{1,S\}}D(v,h)=\sum_{h\in\{1,R,R^2\}}D(v,h)=0,\quad
 M_{-c,d}(w^j)=(-1)^j M_{c,d}(w^j).
\]
The last equality follows by reflection and the reality of the coefficients of $f$. Fix the identity row using \S{}5. The system has rank 33. For $\ell=2,3$ the operator $U_\ell$ at a prime dividing the level extracts coefficients whose indices are multiples of $\ell$. It preserves the one-dimensional cusp space and has eigenvalue $a_\ell=-\ell$ by the eta expansion. The relation $U_\ell f=-\ell f$ gives
\[
 \sum_{r=0}^{\ell-1}[r/\ell,\infty]((\ell w-r)^j)=-\ell M_{0,1}(w^j).
\]
Adding these six equations raises the rank to 36. The certificate \texttt{simbolos.py} generates the rows, performs exact elimination and checks consistency. Thus all values of \eqref{edge} for $P\in\Z[w]$ of degree $\le2$ belong to $\frac16\Z$.

\subsection{Distribution, moments and critical values}
Fix $p\nmid6a_p$, $\alpha=\alpha_p$, $\beta=p^3/\alpha$. For the stabilized form $f_\alpha=f(\tau)-\beta f(p\tau)$ the coefficient formula, using $a_{pn}=a_pa_n-p^3a_{n/p}$, shows that $U_p f_\alpha=\alpha f_\alpha$. The symbol $[x,\infty]_\alpha(P)$ means
\[
 [x,\infty](P)-\frac{\beta}{p}[px,\infty](P(w/p)).
\]
First form the rational symbols of \S{}9. Then introduce the scalar $\beta$ in $\Q_p$. For $a\in\Z$, $r\ge0$ define
\begin{equation}
 \mu(a+p^r\Zp)=\alpha^{-r}[a/p^r,\infty]_\alpha(1).\label{measure}
\end{equation}

\begin{thm}\label{measurethm}
Formula \eqref{measure} gives an even measure with values in $\Zp$. For $j=0,1,2$,
\begin{align}
 \int_{a+p^r\Zp} x^j\,d\mu(x)
  &=\alpha^{-r}[a/p^r,\infty]_\alpha((a-p^rw)^j),\label{local}\\
 \int_{\Zp^\times} x^j\,d\mu(x)
  &=(1-p^j/\alpha)(1-\beta/p^{j+1})M_{0,1}((-w)^j).\label{unit}
\end{align}
In particular, if $E_p=(1-1/\alpha)(1-p^2/\alpha)$, the three moments on the units are $E_p,0,-E_p/6$. For $s\ge1$, replacing $\alpha$ by $H_s/H_{s-1}$ determines modulo $p^s$ each mass of \eqref{measure}, uniformly in $r$.
\end{thm}
\begin{proof}
Periodicity allows us to replace $a$ by $a+p^r$. Reflection gives evenness. On the $p$ subdiscs $a+p^rk$ substitute $w=(v+k)/p$. The polynomial becomes $(a-p^rv)^j$ and summing the forms with factor $1/p$ gives $U_p f_\alpha$. This proves additivity of the right-hand sides of \eqref{local}. The table gives integral masses since $\beta/p=p^2/\alpha$. The coefficient of degree $i\le2$ of the polynomial contains $p^{ri}$, and stabilization only multiplies it by $p^{2-i}/\alpha$. Thus the expression in \eqref{local} differs from $a^j\mu(a+p^r\Zp)$ by an element of $p^r\Zp$. Refining the partition proves that these are the moments of the measure.

For \eqref{unit} subtract the disc $p\Zp$ from $\Zp$ by applying \eqref{local}. For $r=0$, $a=0$, the moment on $\Zp$ is $(1-\beta/p^{j+1})M_{0,1}((-w)^j)$, and on $p\Zp$ it is multiplied by $p^j/\alpha$. The last assertion follows from \eqref{asd} and the fact that raising units to any integral power preserves congruences.
\end{proof}

This is the modular-symbol realization of the even part of the ordinary $L$-function. We use $x^{j}$ for the critical point $j+1$. The factors agree with \cite[Eqs.~2.31--2.32]{bb} after adjusting the period and character convention. The scale is fixed by $A=J(z_*)/(2\pi)^3$. A canonical integral cohomological normalization could differ from this one.

\subsection{Twists and finite reconstruction}
For a primitive even character $\chi$ of conductor $N=p^r$, $r\ge1$, fix a complex realization and a $p$-adic embedding of its field of values. Extend $\chi$ by zero on multiples of $p$. Let $\tau(\chi)=\sum_{a\bmod N}\chi(a)e^{2\pi i a/N}$.

\begin{cor}\label{twist}
With these conventions,
\[
 \int_{\Zp^\times}\chi(x)x^2\,d\mu(x)
 =-\frac{2N^2}{\alpha^r}\,
    \iota_p\!\left(\frac{\tau(\chi)L(f,\overline\chi,3)}{J(z_*)}\right).
\]
The quotient inside $\iota_p$ is algebraic. The table of \S{}9 and the truncation quotient at height $s$ determine the moment modulo $p^s$ in the ring of integers of the character field.
\end{cor}
\begin{proof}
In the sum in \eqref{local}, the part with $\beta$ depends on $a$ modulo $N/p$ after an integral translation of the path. It vanishes by primitivity of the character. In the remaining part put $w=a/N+iy$. Then $(a-Nw)^2=-N^2y^2$. Taking the imaginary part of the integral before weighting by $\chi(a)$ replaces each exponential by its cosine. The parity of $\chi$ gives
\[
 \sum_{a\bmod N}\chi(a)\cos(2\pi na/N)
   =\tau(\chi)\overline\chi(n).
\]
At this weight termwise integration follows from absolute convergence of $\sum |a_n|/n^3$ by Deligne's bound. The integral of $y^2 e^{-2\pi ny}$ is $2/(2\pi n)^3$. Using \S{}5 gives the stated factor. Before multiplication by $\alpha^{-r}$, the initial sum belongs to the character field by the rational table. This proves algebraicity. The precision follows from the same table and Theorem \ref{main}.
\end{proof}

\markbox{This formula describes the passage from one integral to a family of values. The transformed amplitude fixes the complex scale. Truncations of the homogeneous period supply the stabilizing root. The level-six modular structure supplies the symbols. All three ingredients enter the formula.}

\textbf{Example.} For the quadratic character $\chi_5$ and $p=5$ the masses are $5125$, $740$, $740$, $5125$ on the classes $1,2,3,4$ to precision $5^6$. The moments for this character in degrees zero and two are $120/\alpha$ and $-20/\alpha$, respectively. Their residues are $8770$ and $8955$ modulo $15625$. The second requires \eqref{local} or a finer partition. Using only representatives of the four classes loses precision.

\subsection{Sharp divisibility for even twists}
For $(a,N)=1$ and $(N,6)=1$ let $\mathcal M_j(a,N)=[a/N,\infty]((a-Nw)^j)$ have the meaning given in \S{}9.
\begin{thm}\label{int}
For every primitive even character $\chi$ of conductor $N>1$ coprime to six we have
\[
 \boxed{\displaystyle
 \frac{N^2\tau(\chi)L(f,\overline\chi,3)}{120L(f,3)}
 \in\Z[\chi].}
\]
Here $\Z[\chi]$ is the ring generated by the values of $\chi$. The factor $120$ is optimal with this normalization.
\end{thm}
\begin{proof}
We prove that $6 \mathcal M_2(a,N)\equiv-N^2\bmod 60$. On an edge from $b/d$ to $e/c$ with $ed-bc=1$ put $u=ac-Ne$ and $v=ad-Nb$. Its contribution multiplied by six is $Q=6M_{c,d}((uw+v)^2)$ by \eqref{edge}, and $cv-du=N$.

Modulo five the table gives $Q\equiv K(c)u^2-K(d)v^2$, where $K$ takes the values $-1,2,3,-1$ according as the greatest common divisor with six is $1,2,3,6$. Modulo twelve we have
\[
 Q\equiv P(c,u)-P(d,v),\qquad
 P(c,u)=2\mathbf1_{2\mid c}+9\mathbf1_{3\mid c}+6\mathbf1_{2\nmid c}\,u .
\]
Modulo five, it suffices to check in the twelve rows that the mixed coefficient of $Q$ vanishes and the two pure coefficients are as stated. Modulo twelve, both the square and the mixed term with factor two require only $u,v$ modulo six. Taking $c,d,u,v$ from $0$ to $5$, retain the 288 tuples satisfying $\gcd(cv-du,6)=1$ and substitute the three entries of each row into $Q$. The file \texttt{giros.py} gives the complete integer calculation. Both potentials are invariant under changing the sign of the representative.

The sum telescopes from the pair $(N,0)$ to $(0,-N)$. It gives $-N^2$ modulo five and $11\equiv-N^2$ modulo twelve. Hence
\[
 \mathcal M_2(a,N)=-N^2/6+10z_a,\qquad z_a\in\Z,\quad z_a=z_{-a}.
\]
As in Corollary \ref{twist}, the sum $\sum_a\chi(a)\mathcal M_2(a,N)$ equals $-N^2\tau(\chi)L(f,\overline\chi,3)/(6L(f,3))$, without requiring ordinarity. The constant drops out, and the pairs $\{a,-a\}$ give a multiple of $20$ in $\Z[\chi]$. For $N=5$ the values at $1,2$ are $-25/6,35/6$ and the quotient in the theorem equals one.
\end{proof}
For the quadratic character of a prime $p\equiv1\bmod4$ we obtain
\[
 u_p=\frac{p^{5/2}L(f,\chi_p,3)}{120L(f,3)}\in\Z_{>0}.
\]
Positivity follows from the absolutely convergent Euler product. The first six values are $1,8,12,81,104,120$. They were checked by a second numerical evaluation using the Mellin transform in \texttt{mellin.py}.

\subsection{Two Iwasawa invariants at the prime five}
We now use $\mathcal M_0(a,N)=[a/N,\infty](1)$. For the ordinary measure of \S{}9 one can determine the divisibility of \emph{all} masses on the units when $p=5$.

\begin{lem}
If $\gcd(a,N)=\gcd(N,6)=1$, then $\mathcal M_0(a,N)\in N^2+60\Z$.
\end{lem}
\begin{proof}
Choose integers $e,b$, with $b\ne0$, satisfying $eN-6ba=1$. The matrix $\left(\begin{smallmatrix}e&a\\6b&N\end{smallmatrix}\right)$ lies in $\Gamma_0(6)$. Under the corresponding change of variable in $\mathcal M_0(a,N)$ the path goes from $0$ to $-N/(6b)$ and the integrand is $(6bz+N)^2f(z)\,dz$. Putting $z=-1/(6w)$ and using $f(-1/(6w))=36w^4 f(w)$ gives
\[
 \mathcal M_0(a,N)=-6 \mathcal M_2(b,N).
\]
Indeed the new path goes from $\infty$ to $b/N$. The calculation in \S{}9.3 together with $(b,N)=1$ gives the claim.
\end{proof}

Let $\omega$ be the Teichmüller character, $\langle x\rangle=x/\omega(x)$ and $\ell(x)=\log_5\langle x\rangle/\log_5(6)$. For $i=0,2$ define the series of the even branches of the measure by
\[
 \mathscr F_i(T)=\int_{\Z_5^\times}\omega(x)^i(1+T)^{\ell(x)}\,d\mu(x).
\]
For a nonzero series $F=\sum a_nT^n$ in $\Z_5[[T]]$ we take $\mu_{\rm Iw}=\min_n v_5(a_n)$ and let $\lambda_{\rm Iw}$ be the first index attaining the minimum.
\begin{cor}
With the period $A$ of \S{}5, the series $\mathscr F_i(T)/5$ is a unit of $\Z_5[[T]]$ for $i=0,2$. In both branches the Iwasawa invariants are $\mu_{\rm Iw}=1$ and $\lambda_{\rm Iw}=0$.
\end{cor}
\begin{proof}
For $5\nmid a$ and $r\ge1$, the mass of $a+5^r\Z_5$ is
\[
 \alpha^{-r}\big(\mathcal M_0(a,5^r)-(25/\alpha) \mathcal M_0(a,5^{r-1})\big).
\]
By the lemma this belongs to $5\Z_5$. Thus we may divide the measure on the units by five. Since $a_5=6$, we have $\alpha\equiv6\bmod25$. By \eqref{unit} both $E_5$ and $-E_5/6$ have valuation one. After division by five, the moments with $1,x^2$ are units. Modulo five they agree with the constant terms of $\mathscr F_0/5,\mathscr F_2/5$ since $x^2\equiv\omega(x)^2\bmod5$. This proves the result.
\end{proof}
\textbf{A further occurrence of five.} Replacing the multiplier $9$ by $1$ in the last two terms of the numerator of $g$ in \S{}4 gives
\[
 f\equiv \frac{E_4(q)-E_4(q^2)-E_4(q^3)+E_4(q^6)}{240}\pmod5 .
\]
The quotient has integral coefficients. The Sturm bound is four and the first differences, starting in degree one, are $0,-10,-30,-60$. This places the example among congruences with Eisenstein series \cite{bp}. The divisibility of the measure was proved directly.

\markbox{The normalization matters. Dividing the measure on the units by five changes the invariant $\mu_{\rm Iw}$ to zero. The calculation gives no period-independent value and identifies no Selmer group. The absence of zeros of either series in $|T|_5<1$ does persist under nonzero rescaling.}

\section{Data and the improved exponent}
Write $\delta_s(m)$ for the left-hand side of \eqref{asd}. The 6 GB NVIDIA GeForce RTX 3050 computed $H_1$, the truncation of $\mathcal BW$ and that of $\theta U$ at $z_*$ modulo $p^4$. The calculation used a division-free recurrence in the interior and one final inversion. The eta product was calculated separately using Euler's pentagonal number identity. Direct modular arithmetic on the CPU independently reproduced 190 triples.

\begin{center}
\begin{tabular}{lr}
\toprule
Test for $5\le p\le50000$ & Result\\\midrule
Primes processed & 5131\\
$\delta_1(1)\equiv0\bmod p^3$ & 5131\\
$\delta_1(1)\equiv0\bmod p^4$ & only $42979$\\
$p\mid a_p$ & only $47351$\\
Truncation of $\mathcal BW$ vanishing modulo $p$ & 0\\
\bottomrule
\end{tabular}
\end{center}
For the two indicated primes we recomputed $a_p$ by an independent integer product and $H_1$ modulo $p^5$. At $42979$ we obtain $a_p=11903780$ and $v_p(\delta_1(1))=4$. At $47351$ we obtain $a_p=-19319208$ and valuation $3$. An additional residue digit and failure of ordinarity are distinct phenomena here.

\begin{center}
\begin{tabular}{rclrr}
\toprule
$p$ & maximum $s$ & $v_p(\delta_s(1))$ in order & $\alpha\bmod p^{s_{\max}}$ & $\int_{\Zp^\times}x^2\,d\mu$\\\midrule
5&6&3, 7, 12, 16, 20, 24&13006&13670\\
7&5&3, 7, 11, 15, 19&15762&7922\\
11&4&3, 7, 11, 15&13322&12441\\
13&4&3, 7, 11, 15&2235&9936\\
\bottomrule
\end{tabular}
\end{center}
The last two columns use the same modulus in each row. We checked 96 pairs $(p,s)$ at the 40 primes $5\le p\le181$ and $p^s\le32768$. Another test covered 243 triples with $5\le p\le43$, $1\le m\le10$, $mp^s\le5000$. The two tests overlap. Both used exact integer numerators.

\markbox{\textbf{Additional precision \cite{PG19}.} For $p\ge5$, $m\ge1$ and $s\ge1$ we have $v_p(\delta_s(m))\ge4s-1$. In the ordinary case with $H_0(m)$ a unit this gives precision $p^{3s}$ for the root and the masses. Indeed, $E_s=\beta E_{s-1}+\delta_s(m)$ and $v_p(\beta)=3$.}
The proof of \cite{PG19} uses a negative-weight Hecke operator and a trace at level twelve. The argument of \S{}8 also applies to more general constant terms. The counts leave the infinitude of exceptional primes open.

\section{Scope, background and reproducibility}
On the Eisenstein branch one may invert the sum over multiples in the Eichler integral. In \cite{PG18} this gives
\[
 F(q)=\operatorname{Li}_3(q)-\tfrac18\operatorname{Li}_3(q^2)
       -\tfrac13\operatorname{Li}_3(q^3)+\tfrac1{24}\operatorname{Li}_3(q^6).
\]
The complex evaluation of $12F$ at $1$ gives $7\zeta(3)$. The Coleman evaluation of $12(F(q)-p^{-3}F(q^p))$ at $1$ gives $7L_p(3,\omega^{-2})$ with the convention of that paper. On the cuspidal branch the construction uses the symbols of \eqref{measure}. The variable factor in \eqref{fg} precludes passage from one measure to the other by constant rescaling.

\textbf{Scope of the construction.} The description in \S{}2 is an algebraic statement about connections. The interpretation of the banana integral as a higher normal function is due to \cite{bkv}. The parametrization, change of coordinates, constant-term blocks and modular symbols have direct precedents. In fact, applied to the product $(1+x_0)(1+x_0^{-1})R/64$, Theorem 1 of \cite{mv} already gives $H_{s+1}H_{s-1}\equiv H_s^2\bmod p^s$. Its polytope has a unique interior lattice point by symmetry, full dimension and containment in the cube of radius one in the maximum norm. That relation does not specify $a_p$.

The syntomic comparison for the Eisenstein source is studied in \cite{PG20}. The germ identities and matching normalizations alone do not identify this regulator with the cuspidal measure. The arithmetic of twists is developed in \cite{PG21}, and \cite{PG24} distinguishes local boundedness from the global choice of the constant.

\textbf{Reproducible material.} \texttt{conifold.py} uses \texttt{busqueda.cu} and the CUDA module of \cite{PG02}. The files \texttt{alturas.py}, \texttt{multiples.py} and \texttt{simbolos.py} require only standard Python and the accompanying data. The last file checks the three local distributions under every refinement through depth four for $5,7$ and depth three for $11,13$. The file \texttt{giros.py} certifies \S\S{}9.3--9.4.

\small
\section*{Code and reproducibility}
The manuscript, its LaTeX source and the accompanying computational material are archived together at Zenodo, DOI \href{https://doi.org/10.5281/zenodo.25935128}{10.5281/zenodo.25935128}. The archive README lists the scripts and gives the commands for reproducing the checks.

\end{document}